\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{mathrsfs}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  breaklinks=true,
  pdftitle={Can Horizon Growth Compensate for Lost Gauge Information?},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\begin{document}

\title{Can Horizon Growth Compensate for Lost Gauge Information?}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
When a horizon gains generators, must its area increase compensate for the loss of accessible gauge information? We find two mechanisms for a decrease of generalized entropy on ordered complete slices in finite-coupling semiclassical Einstein gravity at fixed topology. On a four-dimensional Schwarzschild--de Sitter quotient, the birth of a horizon component removes a full matrix factor of gauge observables. Its entropy can exceed the added area entropy even though the fields have zero stress. An independent gauge replica calculation gives the same loss. A related quotient gives the decrease on the black-hole event horizon of a connected conformal end. In a second mechanism, a pure compact Maxwell state carries correlations between two visible regions. With electric sectors and the covariant gauge volume included, the late generalized entropy equals twice the early one minus their mutual information. We exhibit a range in which both totals are positive and the difference is negative. These comparisons use the same renormalized action for the mean metric and the entropy.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

The fine-grained semiclassical generalized second law (GSL) asserts that the sum of gravitational entropy and renormalized exterior matter von Neumann entropy cannot decrease along ordered complete Cauchy slices of a future causal horizon~\cite{Wall2011,Wall2012}. For a future-infinite timelike observer $W$, the causal horizon is $\mathcal{H}=\partial I^-(W)$ and the accessible exterior on a complete spacelike Cauchy slice $\Sigma$ is $R=\Sigma\cap I^-(W)$~\cite{Wall2011}; for an asymptotically expanding or asymptotically flat conformal end $\mathscr{I}^+$, the black-hole event horizon is $\partial I^-(\mathscr{I}^+)$ with exterior $\Sigma\cap I^-(\mathscr{I}^+)$. Whenever a later slice $\Sigma_L$ is nowhere earlier than $\Sigma_E$, the forward GSL compares two finite numbers:
\begin{equation}
  \begin{aligned}
 S_{\rm gen}(R_L)&\ge S_{\rm gen}(R_E),\\
 S_{\rm gen}(R)&= S_{\rm grav}^{\rm ren}(\partial R) + S_{\rm out}^{\rm ren}(R).
 \end{aligned}
  \label{eq:gsl}
\end{equation}
Here local gravitational counterterms and matter subtractions are matched in the same covariant path-integral measure. Wall's proof~\cite{Wall2012} relies on classical null focusing to rule out contracting backgrounds and on relative entropy for perturbations of stationary horizons. What happens when new horizon generators enter between $\Sigma_E$ and $\Sigma_L$, enclosing a noncontractible spatial region and removing gauge-invariant information from the exterior? Must the area of the newly born horizon surface always compensate for the lost accessible entropy? Conversely, when no new generators enter and cut topology is fixed, can area fail to grow without a compensating gain in matter entropy?

We compare the two entropies at finite coupling in fixed-topology semiclassical Einstein gravity. The classical metric is sourced by the renormalized quantum expectation of the stress tensor, with the additional classical scalar source specified in Sec.~\ref{subsec:s6}. Throughout we work in units where $\hbar = k_B = 1$ and the speed of light is unity, writing $G_D$ for the renormalized $D$-dimensional Newton constant.

We distinguish two ways that gauge fields enter this comparison~\cite{Soni2015,Donnelly2015,Ball2024}:
\begin{enumerate}
  \item \emph{Ordinary interior matrix factors.} In untwisted finite-group gauge theories, conjugate Wilson loops and dual electric operators supported strictly inside a disappearing handle or projective cap generate a finite-dimensional full matrix algebra $\mathcal{B}(\mathcal{H}_{\rm cap})$. In the normalized identity state the entropy loss equals the logarithm of the lost factor's Hilbert-space dimension. The matched gauge calculation gives the same loss. Because the topological sector is metric-independent at fixed topology, its mean stress tensor, stress noise, and metric response vanish identically.
  \item \emph{Renormalized electric sewing.} At a finite tensor-product regulator the ordinary single-region entropy bounds the classical mutual information of local readouts. The covariant replica includes division by the smooth gauge-transformation volume~\cite{Donnelly2015,Ball2024}. This changes the single-region entropy but preserves separated mutual information. In the compact-photon examples, if the early generalized entropy $S_E$ and the late mutual information $I$ satisfy $S_E<I<2S_E$, then $0<S_L=2S_E-I<S_E$.
\end{enumerate}

Reference~\cite{WenBH2026} studied the loss of one Abelian Wilson measurement at fixed cut genus in a spacetime with one asymptotically anti-de Sitter end; its Supplemental Material (Sec.~6, ``Comparison with a separating circle'') already formulated the genus-five to genus-four loop algebra and its $10\log k$ to $8\log k$ entropy count. Here we construct the explicit ordered surgery on a regular hyperbolic 54-gon cut locus with eight matched corners and arbitrarily small positive length cost, together with new four-dimensional projective-cap, Schwarzschild--de Sitter bridge, faithful charged-field, and propagating compact-photon realizations. The earlier cosmological models used a charged layer or an intrinsic Dirac sheet~\cite{WenCosmo2026}, and a semiclassical bounce linked a horizon comparison to averaged null energy~\cite{WenBounce2026}. The finite-register and compact-photon examples below have increasing area.

\begin{figure}[t]
  \centering
  \includegraphics[width=\columnwidth]{arcs.pdf}
  \caption{Visible regions at the birth of a horizon component for the compact photon (Sec.~\ref{sec:propagating}). (a) Quotient interval $[0,\pi]$. Diamonds mark the observer, open dots the cuts. The early (E) and late (L) slices have $\eta=5\pi/32$ and $7\pi/32$. (b) On the double cover the early visible region is connected, whereas the late one has two separated arcs $A_\pm$. Each point carries a compact circle or torus, suppressed here.}
  \label{fig:arcs}
\end{figure}

Table~\ref{tab:overview} compares the entropy budgets. The three-dimensional handle keeps one separating circle on each slice. The projective cap, the charged fields and the compact photons instead add a whole component. Two further examples keep a fixed set of generators.

\begin{table*}[t]
  \caption{Generalized-entropy steps at the parameter choices in the text. $B$ and $B_b$ denote the added component's area entropy. The free photon entries give leading terms for $t=L/\beta\gg1$; $c$ is the square-torus coefficient in Eq.~\eqref{eq:4d-Wdet}. The last column locates the proofs in the Supplemental Material.}
  \label{tab:overview}
  \begin{ruledtabular}
  \begin{tabular}{llll}
   Spacetime and field & Horizon change & $\Delta S_{\rm gen}$ & Proof \\
   \hline
   4D projective cap, paired fields & One sphere to two & $B-2m\log 2\le -B/2$ & S2 \\
   4D Schwarzschild--de Sitter bridges & Observer or black-hole horizon & $B_b-2m\log 2\le -B_b/2$ & S2 \\
   3D hyperbolic handle & One circle, eight matched corners & $\Delta\mathcal{L}/(4G_3)-2\log k\le-7\log k/4$ & S1 \\
   4D compact photon & One torus to two & $-ct^2$ at $\log Q\simeq 3ct^2/2$ & S4 \\
   3D compact photon & One circle to two & $-2\zeta(3)t^2$ at $\log Q\simeq4\zeta(3)t^2$ & S4 \\
   7D or 4D faithful scalars & One component to two & $<-I_L/8$ & S3 \\
   3D compact Higgs field & One circle to two & $<-7I_Q/32$ for finite $I_Q$ & S4 \\
   4D Maxwell currents & Equal areas & $-(N c_{\rm ch}/12)\log(1+\tau B_2'/Y_0')$ & S5 \\
   4D scalar pulse and Dirac vacuum & Shrinking sphere & $<-3NM^2/h^2$ & S6
  \end{tabular}
  \end{ruledtabular}
\end{table*}

\section{A projective cap and paired gauge fields}
\label{sec:cap}

Let $C$ be a compact connected component of a regular early cut of a future horizon $\mathcal{H}$. Assume each point of $C$ lies on a unique continuously varying future null generator with no future endpoints before a later Cauchy slice $\Sigma_L$ whose cut $\mathcal{H}\cap\Sigma_L$ is a manifold. Following generators defines a continuous map from $C$ into $\mathcal{H}\cap\Sigma_L$. This map is injective: two distinct generators meeting transversely could be rounded into a timelike curve, violating achronality of $\mathcal{H}$, whereas coincident tangents yield the same geodesic. By invariance of domain and compactness, the image of $C$ is both open and closed, hence a full connected component of the late cut~\cite{Giulini}. Consequently, two smooth compact spheres cannot smoothly merge into one under these hypotheses. New components can be born at a crease strictly between $\Sigma_E$ and $\Sigma_L$, at the cost of their full horizon area.

\subsection{Regular projective-cap geometry}
\label{subsec:cap-geom}

Consider the four-dimensional Nariai cover $dS_2(L)\times S^2(L)$ with metric
\begin{equation}
  ds^2 = L^2\bigl[\sec^2\eta\,(-d\eta^2 + dx^2) + d\Omega_2^2\bigr],
  \label{eq:nariai}
\end{equation}
where $-\pi/2 < \eta < \pi/2$ and $x \in \mathbb{R}/2\pi\mathbb{Z}$. Divide by the involution $J:(x,u)\mapsto (-x,-u)$ with $u\in S^2$. Reversing $x$ and taking the antipode on $S^2$ together preserve spatial orientation. The action is free even at the folds $x=0$ and $x=\pi$, so the quotient spacetime is completely smooth, with no boundary wall or orbifold singularity. Each factor has Ricci tensor $L^{-2}g$ on its own block, solving the vacuum Einstein equation with $\Lambda = L^{-2}$ and uniform Kretschmann scalar $R_{abcd}R^{abcd} = 8/L^4$. Both time orientation and the global Cauchy time $\eta$ descend to the quotient. Each constant-$\eta$ slice $M_\eta$ is compact and complete: its fundamental interval is $x\in [0,\pi]$ with the end spheres antipodally folded, so each end forms a projective cap $P \cong \mathbb{RP}^3\setminus B^3$ (the twisted interval bundle over $\mathbb{RP}^2$) and $M_\eta \cong \mathbb{RP}^3 \# \mathbb{RP}^3$.

Fix the observer worldline $W$ as the projection of the future-complete timelike geodesic at $x = a = \pi/4$, $u=u_0$. Putting $s = \pi/2 - \eta$, the exact accessible past on the fundamental interval is
\begin{equation}
  R(\eta) = I^-(W)\cap M_\eta
  = \{(x,u) : |x-a| < s\}/\text{end folds}.
  \label{eq:cap-past}
\end{equation}
Indeed, any timelike curve satisfies $|dx/d\eta|<1$, and the shortest circle distance from $x\in[0,\pi]$ to either lift $\pm a$ is $|x-a|$. Conversely, whenever $|x-a|<s$, a timelike curve can move at fixed $u$ to the nearest lift in finite conformal time and then use the infinite remaining proper time to cross $S^2$ to $u_0$. Equation~\eqref{eq:cap-past} therefore determines $\partial I^-(W)$ globally without selecting a null sheet by hand.

Compare the ordered slices $\eta_E = 0$ and $\eta_L = 3\pi/8$. At $\eta_E$, $R(\eta_E)$ runs from the included folded end $x=0$ to the cut sphere $x=3\pi/4$; the early cut is a single $S^2$. At $\eta_L$, $R(\eta_L)$ is the open cylinder $(\pi/8, 3\pi/8)\times S^2$; the late cut consists of two $S^2$ components. The right sheet $x=a+s$ is present on both slices, while the new left sheet $x=a-s$ ($s<a$) is born at the folded end $x=0$ at $\eta = \pi/4$, disjoint from both cuts. Both sheets are smooth null products with vanishing null second fundamental forms and infinite future affine length $\int^{\pi/2}\sec^2\eta\,d\eta = \infty$. Each cut sphere has area $4\pi L^2$, so the exact Einstein--Hilbert area step is
\begin{equation}
  B = \Delta S_{\rm EH} = \frac{\pi L^2}{G_4}.
  \label{eq:cap-area}
\end{equation}

\subsection{Paired finite gauge fields and interior matrix factors}
\label{subsec:cap-matter}

Couple gravity to two independent untwisted finite gauge theories of form degrees $p=1$ and $p=2$, each with Abelian gauge group $A = (\mathbb{Z}/2)^m$ of order $d = |A| = 2^m$ (exact local finite-homotopy topological quantum field theories with targets $K(A,1)$ and $K(A,2)$~\cite{Freed1991,Liu2021}). On any triangulated closed Euclidean 4-manifold $X$, place an $A$-valued cochain on the $p$-cells, enforce zero coboundary on $(p+1)$-cells, and divide by coboundary gauge shifts (including the redundancy of 1-cochain shifts for $p=2$). Writing $C^j$, $Z^j$, and $H^j$ for cochains, cocycles, and cohomology with coefficients in $A$, the relation $|Z^j| = |H^j|\,|C^{j-1}|/|Z^{j-1}|$ yields the normalized state sums
\begin{equation}
  \begin{aligned}
  Z_1(X)&=\frac{|Z^1|}{|C^0|}=\frac{|H^1|}{|H^0|},\\
  Z_2(X)&=\frac{|Z^2|\,|C^0|}{|C^1|}=\frac{|H^2|\,|H^0|}{|H^1|}.
  \end{aligned}
  \label{eq:z1z2}
\end{equation}
Their product simplifies to
\begin{equation}
  Z_{\rm pair}(X) = Z_1(X)Z_2(X) = |H^2(X;A)| = d^{b_2(X)},
  \label{eq:zpair}
\end{equation}
where every Betti number $b_j$ is computed over the field $\mathbb{F}_2$, retaining mod-2 torsion. Both gauge volumes in Eq.~\eqref{eq:z1z2} belong to the local gluing measure rather than being adjusted on an entangling surface. The sums are independent of triangulation and metric at fixed topology, with $Z_{\rm pair}(S^4)=1$.

On the spatial slice $M = \mathbb{RP}^3 \# \mathbb{RP}^3$, the cylinder evolution implements orthogonal flatness and gauge-averaging projectors, giving the physical Hilbert space $\ell^2(H^1(M;A))\otimes\ell^2(H^2(M;A))$ with unit time evolution. These are exact local constraints, not large finite energy penalties, so there is no thermal bath of constraint violations. For each form degree $p$, gauge-invariant observables include holonomy characters on closed mod-2 $p$-cycles (acting diagonally) and cocycle shifts Poincaré dual to closed $(3-p)$-cycles (supported in an arbitrarily thin tubular neighborhood of the dual cycle). Their commutator is the sign of the mod-2 intersection number per bit.

Inside each projective cap $P_i$ ($i\in\{0,\pi\}$), choose a projective line in $H_1(P_i;\mathbb{F}_2)$ and a projective plane in $H_2(P_i;\mathbb{F}_2)$ avoiding the excised ball; after transverse displacement their mod-2 intersection number is unity, while cycles in opposite caps are disjoint. Because the separating sphere bounds a cap, these two lines and two planes generate $H_1(M;\mathbb{F}_2)$ and $H_2(M;\mathbb{F}_2)$. Characters distinguish all cohomology classes and shifts produce all matrix units, decomposing the Hilbert space and the early and late exterior algebras into ordinary matrix factors:
\begin{align}
  \mathcal{H} &= \mathcal{H}_0 \otimes \mathcal{H}_\pi, \qquad
  \dim\mathcal{H}_i = d^2, \nonumber \\
  \mathcal{A}_E &= \mathcal{B}(\mathcal{H}_0)\otimes \mathbf{1}, \qquad
  \mathcal{A}_L = \mathbb{C}\mathbf{1}.
  \label{eq:cap-algebras}
\end{align}
Every operator supported in $R(\eta_E)$ commutes with $\mathcal{B}(\mathcal{H}_\pi)$, and every operator supported in $R(\eta_L)$ commutes with both $\mathcal{B}(\mathcal{H}_0)$ and $\mathcal{B}(\mathcal{H}_\pi)$ since cap generators can be pushed into arbitrarily thin end collars. This commutant argument rules out candidate non-Wilson operators as well; in particular, the late cylinder $S^2$ is null-homologous in $M$ even over $\mathbb{F}_2$, so no fluctuating total flux threads it.

Prepare the single global state $\rho = \mathbf{1}_{\mathcal{H}}/d^4$ on $M$, with no external purifying register. It is invariant under basis changes and cylinder evolution. Restricting $\rho$ to the physical matrix factors in Eq.~\eqref{eq:cap-algebras} gives the exact accessible von Neumann entropies $S_{\rm out}(E) = 2\log d$ and $S_{\rm out}(L) = 0$. The loss comes from two conjugate noncommuting pairs of logical operators per copy, not from counting redundant gauge descriptions.

\subsection{Replica verification, matching, and exact backreaction}
\label{subsec:cap-replica}

The global trace state permits an exact replica evaluation using the full gauge-gluing measure~\eqref{eq:zpair}, without assuming Euclidean preparation of the Lorentzian spacetime (Supplemental Material, Sec.~S2). Tracing the identity cylinder gives $X_1 = M\times S^1$. To form the $n$-sheeted replica $X_n(R)$, glue $n$ cylinders cyclically across $R$ and directly to themselves across $M\setminus R$, smoothing the branch locus by metric independence.

Project $X_n(R)$ onto the $[0,\pi]\times S^1$ base. Each cut sphere creates one order-$n$ branch point; over an end cap included in $R$ the sheets join into a single boundary circle, whereas over an excluded end cap they form $n$ boundary circles. The base is connected because a branch monodromy is an $n$-cycle. Letting $b$ denote its number of boundary circles, cell counting gives
\begin{align}
  (b_E, \chi_E^{\rm base}) &= (n+1,\, 1-n), \nonumber \\
  (b_L, \chi_L^{\rm base}) &= (2n,\, 2-2n).
  \label{eq:base-chi}
\end{align}
Both bases therefore have genus zero. Over the truncated base the manifold is a product with $S^2$; restoring $b$ copies of $P\times S^1$ along $S^2\times S^1$ adds zero Euler characteristic and gives $\chi(X_n) = 2(2-b)$. In first $\mathbb{F}_2$-homology, the planar base contributes $b-1$ generators and each attached cap contributes one projective line (its $S^1$ factor is identified with the attaching circle, and the Mayer--Vietoris interface map is injective by projection onto distinct cap time circles), yielding $b_1(X_n) = (b-1)+b = 2b-1$. Poincaré duality on the closed 4-manifold $X_n$ then yields $b_2(X_n) = \chi(X_n) - 2 + 2b_1(X_n) = 2b$. In particular $b_2(X_1)=4$, matching $\dim\mathcal{H}=d^4$. The normalized replica moments are therefore
\begin{equation}
  \frac{Z_{\rm pair}(X_n(E))}{Z_{\rm pair}(X_1)^n} = d^{2-2n}, \qquad
  \frac{Z_{\rm pair}(X_n(L))}{Z_{\rm pair}(X_1)^n} = 1,
  \label{eq:cap-replicas}
\end{equation}
reproducing the exact matrix-factor moments of Eq.~\eqref{eq:cap-algebras} without analytic continuation of integer labels.

Evaluating $Z_1$ and $Z_2$ separately illuminates why pairing form degrees removes edge-constant ambiguity. Their exponents on $X_n$ are $b_1-b_0 = 2b-2$ and $b_2-b_1+b_0 = 2$, yielding individual entropy contributions $(0, 2\log d)$ at E and $(-2\log d, 2\log d)$ at L. Relative to the matrix-factor count $(\log d, 0)$ per field, $Z_1$ and $Z_2$ carry equal and opposite shifts $\mp\log d$ per cut sphere that cancel identically in $Z_{\rm pair}$. An independent cellular extended-link check confirms this cancellation: for a separating sphere with $N_0$ vertices and $N_1$ edges, 0-cochain gauge shifts across the cut produce $(N_0-1)\log d$ of entropy while 1-cochain shifts modulo closed (hence exact) boundary 1-cochains produce $(N_1-N_0+1)\log d$; their sum is a pure local edge count $N_1\log d$ with zero residual topological constant.

We take the renormalized metric action to be pure Einstein--Hilbert with $\Lambda>0$ and vanishing independent Euler coupling. Any reallocation of a local term---for example multiplying $Z_{\rm pair}(X)$ by $\exp[u\chi(X)]$---shifts matter and gravitational entropies by opposite amounts $\pm u\chi(C)$ and cancels from $S_{\rm gen}$. Because the finite sector has no metric-dependent propagator, its unitary cylinder evolution is identical for any two metric histories $g_\pm$, giving the exact closed-time-path influence functional
\begin{equation}
  \mathcal{F}[g_+,g_-] = \mathrm{Tr}\bigl(U[g_+]\rho U[g_-]^\dagger\bigr) = 1.
  \label{eq:ctp}
\end{equation}
Mean stress, stress noise, and metric response (including contact terms) vanish identically at every finite $m$. Thus the vacuum metric~\eqref{eq:nariai} solves the semiclassical equations for every $m$.

Fixing once the integer $m = \lceil 3B/(4\log 2) \rceil$ gives
\begin{equation}
  \Delta S_{\rm gen} = B - 2m\log 2 \le -\frac{B}{2},
  \label{eq:cap-result}
\end{equation}
with both total generalized entropies strictly positive ($S_E = B + 2m\log 2$, $S_L = 2B$). On the exact same geometry and couplings, replacing $\rho$ by a pure holonomy product state sets both physical-factor entropies to zero and reverses Eq.~\eqref{eq:cap-result} to $+B$. Conversely, for \emph{any} state of this theory, subadditivity bounds the entropy drop upon discarding a factor of dimension $D_0$ by $\log D_0$: a register-only mechanism necessarily requires $D_0 > e^B$. A single cyclic group $\mathbb{Z}_k$ cannot achieve this on projective caps because $|H^p(\mathbb{RP}^3;\mathbb{Z}_k)|=\gcd(2,k)$ for $p=1,2$.

\subsection{Nondegenerate Schwarzschild--de Sitter bridges: single observer versus black-hole event horizon}
\label{subsec:bridges}

To separate the horizon-birth effect from the degenerate Nariai geometry---and to test a black-hole event horizon of a connected conformal infinity---we use the vacuum Schwarzschild--de Sitter (SdS) quotients of Schleich and Witt~\cite{Schleich2009} (Example~4; Supplemental Material, Sec.~S2.6). For $0 < r_b < r_c$, define
\begin{align}
  R_0^2 &= r_b^2 + r_b r_c + r_c^2 = \frac{3}{\Lambda}, \qquad
  \mu = \frac{r_b r_c(r_b + r_c)}{2 R_0^2}, \nonumber \\
  f(r) &= 1 - \frac{2\mu}{r} - \frac{r^2}{R_0^2}
  = \frac{(r-r_b)(r_c-r)(r+r_b+r_c)}{R_0^2 r}.
  \label{eq:sds}
\end{align}
Construct time-symmetric initial data $dx^2 + r(x)^2 d\Omega_2^2$, $K_{ij}=0$, by integrating $(r')^2 = f(r)$ from $r(0)=r_b$ to $r(D)=r_c$, where $D = \int_{r_b}^{r_c} dr/\sqrt{f(r)}$. Simple zeros of $f$ make the even extensions smooth ($r'' = f'/2$), solving the Hamiltonian constraint ${}^{(3)}R = 2\Lambda$, and each static block $-f\,dt^2 + dr^2/f + r^2 d\Omega_2^2$ extends smoothly across its horizons in Kruskal coordinates. Reflecting the spatial data at $x=0$ and $x=D_*$ composed with the $S^2$ antipode gives a free, orientation-preserving quotient whose Cauchy development yields two distinct spacetimes:
\begin{itemize}
  \item \emph{Black--cosmological quotient (BC, $D_*=D$, single observer).} The compact slice joins one black throat ($r_b$) to one cosmological throat ($r_c$). Fix a static future-infinite worldline $W$ at $r_b < r_* < r_c$ with fixed angles. Its lifts occupy both static wedges at each throat, so every static event can signal a lift, whereas future black ($r\to 0$) and future cosmological ($r\to\infty$) wedges cannot return to any static block. Near each bifurcation sphere the accessible exterior is $T_i < |X_i|$ in Kruskal coordinates; the early cut ($r_c$) and newly born cut ($r_b$) are both components of $\partial I^-(W)$.
  \item \emph{Double-black-throat quotient (BB, $D_*=2D$, connected conformal end).} The compact slice joins two black throats ($r_b$) across one expanding cosmological bridge in the middle. Modulo the two reflections there is a single expanding block whose future conformal infinity $\mathscr{I}^+$ is connected, with topology $\mathbb{R}\times S^2$ and conformal metric $dt^2/R_0^2 + d\Omega_2^2$ at $1/r=0$. Both static blocks and the middle bridge lie in $I^-(\mathscr{I}^+)$; only the two future black wedges are omitted. Near both throats the exterior is again $T_i < |X_i|$, but now both cuts lie purely on the black-hole event horizon $\partial I^-(\mathscr{I}^+)$, with no cosmological sphere counted.
\end{itemize}

In either spacetime, let $\tau$ be Gaussian normal proper time near the time-symmetric slice, and choose a smooth even profile $h(x)$ with $|h|\le 1$ equal to $-1$ near $0$ and $+1$ near $D_*$ (and near the middle bridge in BB). For sufficiently small fixed $\epsilon>0$, the graphs
\begin{equation}
  \tau_E = \epsilon h(x), \qquad \tau_L = 2\epsilon
  \label{eq:bridge-slices}
\end{equation}
are smooth ordered spacelike Cauchy slices inside a uniform regular collar where the Kretschmann scalar is $48\mu^2/r^6 + 8\Lambda^2/3 = O(r_b^{-4})$. Because the free quotient interchanges the two Kruskal horizon intersections at a throat, each cut component is a smooth $S^2$, and the new generators enter at a projective plane strictly between $\Sigma_E$ and $\Sigma_L$, with unbounded future affine parameter along each Killing sheet. The areas jump from $4\pi r_c^2$ to $4\pi(r_b^2+r_c^2)$ in BC, and from $4\pi r_b^2$ to $8\pi r_b^2$ in BB. By isotopy along the regular collar, the paired gauge theory~\eqref{eq:zpair} has the identical exterior algebras~\eqref{eq:cap-algebras}, giving in both cases
\begin{equation}
  \begin{aligned}
  B_b&=\frac{\pi r_b^2}{G_4},\qquad \Delta S_{\rm out}=-2\log d,\\
  \Delta S_{\rm gen}&=B_b-2m\log 2.
  \end{aligned}
  \label{eq:bridge-result}
\end{equation}
Taking, for instance, $r_b = N\sqrt{G_4}$ ($N\gg 1$), $r_c = 4r_b$, and $m = \lceil 3B_b/(4\log 2)\rceil$ gives $\Delta S_{\rm gen} \le -B_b/2$ for both the single-observer horizon (BC) and the black-hole event horizon (BB). The relative weight of the constrained instanton on the cover involves the larger cost $\pi r_br_c/G_4=4B_b$~\cite{Morvan2022}. This comparison of preparations is separate from the normalized Lorentzian experiment (Supplemental Material, Secs.~S2.8--S2.9).

\section{One separating circle and a lost handle}
\label{sec:handle}

In Sec.~\ref{sec:cap}, the horizon cut gained a second connected component, and pairing form degrees $p=1,2$ cancelled the per-component edge shift. Can a horizon instead keep a \emph{single separating circle} on both cuts while shifting a full spatial handle across the horizon at arbitrarily small positive length cost? Working in three spacetime dimensions provides a sharp comparison in which a single untwisted finite gauge theory computes the drop purely inside an interior matrix factor, without assigning a sign to an isolated topological edge constant (Supplemental Material, Sec.~S1).

\subsection{Hyperbolic de Sitter geometry and horizon length}
\label{subsec:handle-geom}

Consider 3D Einstein gravity with $\Lambda = L^{-2}$ coupled to untwisted $\mathbb{Z}_k$ gauge theory~\cite{Freed1991}, written in continuum form with two compact connections as
\begin{equation}
  I_f = \frac{k}{2\pi}\int B \wedge dA,
  \label{eq:bf-action}
\end{equation}
or equivalently as the normalized finite-group state sum. As in Sec.~\ref{sec:cap}, every fixed-topology metric variation vanishes, so stress tensor, stress noise, and response are identically zero.

Let $(S,h)$ be a closed oriented genus-five hyperbolic surface of constant curvature $-1$, constructed explicitly below, and take the warped de Sitter metric
\begin{equation}
  ds^2 = -d\tau^2 + L^2\sinh^2(\tau/L)\,h
  = \frac{L^2}{\sinh^2 u}(-du^2 + h),
  \label{eq:hyp-ds3}
\end{equation}
with $u = \log\tanh(\tau/2L) < 0$ and $\tau>0$. This satisfies $R_{ab} = 2g_{ab}/L^2$ exactly and has no future quotient singularity. Fix a future-complete observer at a point $o\in S$, and write $r = d_h(o,x)$. A point $(u,x)$ can send a timelike signal to $o$ if and only if $u < -r$, so the causal horizon is $\mathcal{H} = \{u = -r\}$ away from the unattained tip $u=0$, with complete future generators ($\int^0 L^2 du/\sinh^2 u = \infty$)~\cite{Wall2011}.

Before the spatial cut locus $\Gamma\subset S$ of $o$, geodesic polar coordinates $h = dr^2 + \sinh^2 r\,d\varphi^2$ give the horizon line element $L|d\varphi|$, independent of the time graph. For any smooth spacelike Cauchy graph $u = F(x)$ with $|\nabla_h F|<1$, the accessible exterior is $F+r < 0$. Along every radial geodesic from $o$, $F+r$ increases strictly from a negative value; hence the inaccessible interior is a neighborhood thickening of the included cut-locus subset
\begin{equation}
  K(F) = \{q\in\Gamma : F(q) + r(q) \ge 0\},
  \label{eq:cut-subset}
\end{equation}
whose topology is determined by the ribbon structure of $\Gamma$ (at an included trivalent vertex, the three incident radial strips fill a disk). Pulling back $L|d\varphi|$ along the two minimizing lifts of each included edge interior yields the exact horizon length
\begin{equation}
  \mathcal{L}(F) = 2L\int_{K(F)} \frac{\sqrt{1-r_s^2}}{\sinh r}\,ds_h,
  \qquad r_s = \frac{dr}{ds_h},
  \label{eq:handle-length}
\end{equation}
where vertices and transverse endpoints have measure zero. Equation~\eqref{eq:handle-length} shows how a fixed handle can cross the horizon at arbitrarily small length cost.

\subsection{Explicit 54-gon cut locus, ordered surgery, and matched corners}
\label{subsec:54gon}

Start with a one-faced theta ribbon graph (two vertices joined by three edges with identical cyclic ordering at both vertices), whose oriented thickening is a one-holed torus. Subdivide one edge at four vertices and attach four bridges leading to four peripheral copies of the one-faced theta graph, meeting each copy at a subdivision vertex called a \emph{terminal}. Joining by a bridge merges boundary cycles, producing a trivalent ribbon graph with 18 vertices, 27 edges, and a single face ($\chi = -8$, genus 5). Equip the single face with a regular hyperbolic 54-gon of interior angles $2\pi/3$ and glue paired sides. Three corners meet at each vertex with no cone defect. Radial distance from the polygon center $o$ is continuous across paired sides and globally 1-Lipschitz with unit gradient in the tile, proving that the 54-gon is the Dirichlet cell of $o$ and that the cut locus $\Gamma$ coincides identically with the side graph. Denote its inradius and circumradius by $r_0$ and $R$; along each edge at signed distance $s$ from the midpoint, $\cosh r = \cosh r_0\cosh s$, with inward radial slope $-1/2$ along every incident leg at a vertex.

For small dimensionless $\delta>0$, define two nested subgraphs $K_1 \subset K_2 \subset \Gamma$:
\begin{enumerate}
  \item $K_1$ includes the central theta graph minus short open middle intervals on its two unsubdivided edges, plus the four bridges stopping just short of the four terminals, and no peripheral edges. Thus $K_1$ is a tree with eight leaves; its thickening is a disk, so the accessible exterior $A_1$ has genus five and one boundary circle.
  \item $K_2$ closes both central gaps, reaches all four terminals, and extends slightly along both outgoing legs at each terminal. Thus $K_2$ again has eight leaves; its thickening is a one-holed torus with contractible arms, so $A_2$ has genus four and one boundary circle. Exactly one handle crosses behind the horizon.
\end{enumerate}

To realize $K_1$ and $K_2$ by smooth, ordered spacelike Cauchy graphs $F_1 \le F_2$, use normal coordinates near each terminal with unit vector $v$ pointing back along the bridge and set
\begin{equation}
  F_{1,2} = -R + \frac{3}{4}\,v\cdot X \mp \delta.
  \label{eq:terminal-model}
\end{equation}
At the vertex, the outward directional slopes of $F+r$ are $+1/4$ back along the bridge and $-7/8$ along both outgoing legs (at $120^\circ$ to $v$), placing one transverse leaf on the bridge for $F_1$ at distance $4\delta + O(\delta^2)$ and two transverse leaves on the outgoing legs for $F_2$ at distance $(8/7)\delta + O(\delta^2)$. Near each of the two gap midpoints, prescribe along the edge
\begin{equation}
  F_{1,2}(s) = -r(s) + \frac{1}{4}\bigl(\sqrt{s^2+\delta^2}-\delta\bigr)\mp\delta,
  \label{eq:gap-model}
\end{equation}
extended with zero normal derivative in a narrow strip. On $F_1$, $F_1+r$ vanishes transversely at $s=\pm\sqrt{24}\,\delta$, whereas $F_2+r>0$ throughout the gap. Because $-r$ on $\Gamma$ has a strict Lipschitz margin below unity (limiting edge and vertex slopes are at most $1/2$), logarithmic-distance interpolation joins Eqs.~\eqref{eq:terminal-model}--\eqref{eq:gap-model} to signed offsets away from the crossings and extends to smooth ordered spacelike Cauchy graphs on all of $S$ (Supplemental Material, Sec.~S1).

At each of the eight leaves on either cut, two totally geodesic null planes of de Sitter space meet along a spacelike crease, forming a corner. Ordered pairs of transverse null directions at a point are related by Lorentz transformations and generator rescalings: in local coordinates with null directions $(1,\pm 1,0)$ and crease along the third axis $Y$, the spacelike plane $T=vY$ sweeps the wedge opening angle $2\arcsin|v|$ across $(0,\pi)$. Splicing identical spacelike germs in disjoint balls of radius a small fixed multiple of $\delta$ around all sixteen leaves matches the eight local corner geometries between $F_1$ and $F_2$ without introducing new zeros or reversing the ordering, cancelling any local corner-entropy ambiguity.

Summing the added $h$-lengths in $K_2\setminus K_1$ gives $4\sqrt{24}\,\delta$ from the two gaps, $16\delta+O(\delta^2)$ from the four bridges, and $(64/7)\delta+O(\delta^2)$ from the eight terminal stubs---strictly below $60\delta$ for sufficiently small $\delta$. Since $\sqrt{1-r_s^2}/\sinh r \le (\sinh r_0)^{-1}$, Eq.~\eqref{eq:handle-length} implies
\begin{equation}
  0 < \mathcal{L}_2 - \mathcal{L}_1 \le C_0 L\delta, \qquad
  C_0 = \frac{120}{\sinh r_0}.
  \label{eq:handle-cost}
\end{equation}

\subsection{Exterior loop algebra and entropy step}
\label{subsec:handle-entropy}

The physical Hilbert space of~\eqref{eq:bf-action} is $\ell^2(H^1(S,\mathbb{Z}_k))$ of dimension $k^{10}$~\cite{Freed1991}. Multiplication by a holonomy phase and addition of a Poincaré-dual cocycle along oriented closed curves have commutator phase $\exp(2\pi i\,\mathrm{intersection}/k)$ and generate a full matrix algebra $M_{k^2}$ per handle (even at composite $k$, via the finite Fourier basis of matrix units). As shown for a separating circle in Ref.~\cite{WenBH2026} (Supplemental Material, Sec.~6, ``Comparison with a separating circle''), the separating boundary circle is null-homologous with no shared boundary charge in the unpunctured Abelian theory, so the loop algebras of a genus-$h_A$ accessible side and its complement are mutual commutants with accessible factor $M_{k^{2h_A}}$. Restricting the global identity state $\rho = \mathbf{1}/k^{10}$ gives
\begin{equation}
  S_{\rm loop}(A_1) = 10\log k, \qquad S_{\rm loop}(A_2) = 8\log k.
  \label{eq:handle-loop}
\end{equation}
As a finite-regulator check, holding boundary vertex values fixed on a lattice with $m$ interface vertices yields $k^{m-1}$ orthogonal equally weighted gauge-orbit blocks modulo one common shift, giving $S_{\rm links}(A) = (m - 1 + 2h_A)\log k$~\cite{Soni2015}. The local cut-link count $m\log k$ is matched with the area coefficient in that prescription, while the single topological constant $-\log k$ per connected separating circle cancels identically between $A_1$ and $A_2$.

In 3D Einstein gravity with matched couplings and identical corner germs, the purely Einstein conical entropy is $\mathcal{L}/(4G_3)$ (rounding corners at proper radius $s$ shifts length by $O(s)$ without changing homology, and the null second fundamental form vanishes on smooth arcs). Combining Eqs.~\eqref{eq:handle-cost} and~\eqref{eq:handle-loop} gives
\begin{equation}
  \Delta S_{\rm gen} = \frac{\mathcal{L}_2 - \mathcal{L}_1}{4G_3} - 2\log k.
  \label{eq:handle-result}
\end{equation}
Putting $\gamma_3 = L/G_3 \gg 1$ and selecting once $k = \lceil\exp(\gamma_3^{3/4})\rceil$ and $\delta = (\log k)/(C_0 \gamma_3)$, Eq.~\eqref{eq:handle-cost} gives $\Delta S_{\rm gen} \le -\frac{7}{4}\log k$. All macroscopic graph lengths are fixed in units of $L$, while the new surgery features have proper scale $w \asymp L\delta \asymp G_3\log k$, satisfying $G_3 \ll \sqrt{LG_3} \ll w \ll L$. The total gauge entropy is $o(L/G_3)$, keeping both total entropies positive. At fixed topology, 3D gravity has no local propagating polarizations; a generic small deformation of the hyperbolic structure preserves the trivalent locus and strict inequalities. A microscopic realization would have to preserve the loop algebra and entropy matching at width $w\asymp G_3\log k$.

\section{Propagating fields and two quantizations}
\label{sec:propagating}

Sections~\ref{sec:cap} and~\ref{sec:handle} relied on exact topological sectors carrying a large global register. In the free examples below the universe instead occupies a single \emph{pure} state of ordinary propagating quantum fields with a fixed finite number of polarizations, and the exact quantum stress tensor backreacts on the geometry. The key tool is a dual quantization of one Euclidean partition function $W$, which fixes both the backreacted horizon area and the single-region matter entropy simultaneously (Supplemental Material, Sec.~S4).

\subsection{Double covers and the observer horizon}
\label{subsec:prop-geom}

We treat the orientable four-dimensional geometry and its three-dimensional counterpart in parallel. In 4D, start from the product of $dS_2(L)$ with a flat square two-torus $T^2_\beta$ of periods $\beta$,
\begin{equation}
  d\tilde{s}^2 = L^2\sec^2\eta\,(-d\eta^2 + dx^2) + dy^2 + dz^2,
  \label{eq:ds2-t2}
\end{equation}
with $-\pi/2 < \eta < \pi/2$, $x\sim x+2\pi$, and $y\sim y+\beta$, $z\sim z+\beta$. Quotient by the free, orientation-preserving involution
\begin{equation}
  J_4 : (x,y,z) \longmapsto (-x,\, y+\beta/2,\, -z).
  \label{eq:J4}
\end{equation}
In 3D, omit $z$ to form $dS_2(L)\times S^1_\beta$ divided by the free, time-orientation-preserving involution $J_3:(x,y)\mapsto (-x, y+\beta/2)$ whose spatial slices are Klein bottles. In either dimension, write $F$ for the compact fiber ($T^2_\beta$ in 4D, $S^1_\beta$ in 3D).

On the quotient, take two identical copies of a local bosonic theory $\mathcal{T}$ forming a local system that exchanges all fields, gauge transformations, and bundles across the nontrivial deck transformation $J$ (without projecting onto exchange singlets). In every local chart the action is the sum of two interacting or free copies of $\mathcal{T}$, equivalently the action of one copy of $\mathcal{T}$ integrated over the smooth double cover with the pulled-back metric. Metric variations therefore source the quotient Einstein equation with exactly \emph{twice} the one-copy cover stress tensor.

Fix a future-complete timelike observer $W$ at $x = a = 5\pi/16$ and fixed fiber coordinates, and compare the ordered slices
\begin{equation}
  \eta_E = \frac{5\pi}{32}, \qquad \eta_L = \frac{7\pi}{32}.
  \label{eq:prop-cuts}
\end{equation}
As shown in Fig.~\ref{fig:arcs}(a), the accessible past on the quotient interval $[0,\pi]$ is again $|x-a|<\pi/2-\eta$ modulo the end folds: at $\eta_E$, the exterior is $0\le x < 21\pi/32$ (one smooth fiber cut); at $\eta_L$, it is $\pi/32 < x < 19\pi/32$ (two smooth fiber cuts). The left horizon sheet is born at the fold $x=0$ at $\eta = 6\pi/32$, strictly between the slices. Each component is a smooth full fiber ($T^2_\beta$ or $S^1_\beta$), a fixed fraction of $L$ from the crease. The generators have infinite future affine length and the spacetime curvature is $O(L^{-2})$.

On the cover $[-\pi,\pi]\times F$ [Fig.~\ref{fig:arcs}(b)], the early \emph{complement} lifts to a single arc of half-width $11\pi/32$ centered at $\pi$ (times $F$), whereas the late \emph{visible} region lifts to two disjoint arcs $A_\pm$ of half-width $9\pi/32$ centered at $\pm 5\pi/16$ (times $F$). In the unit $dS_2$ embedding, each centered arc of half-width $s=\pi/2-\eta$ has endpoints $(\tan\eta,\tan\eta,\pm 1)$; a de Sitter boost rescales the first two entries together, making all three single-arc domains isometric. Moreover, each $A_\pm$ contains on the equator $\eta=0$ an open arc of half-width $9\pi/32 - 7\pi/32 = \pi/16$ about $\pm a$, so equal-time measurements on the preparation slice lie strictly inside the late visible regions.

Prepare the single global pure state on the cover by the Euclidean path integral on $D^2\times F$ cut at the equator of the round sphere $S^2_L$, with Gauss projection and norm $Z_{\mathcal{T}}(X)$, where $X = S^2_L\times F$. Because the global state is pure and the three single-arc domains are isometric, the renormalized exterior matter entropies are $s$ at $\eta_E$ and $2s - I$ at $\eta_L$, where $s$ is the single-arc cover entropy (including both endpoints) and $I = I(A_+:A_-)$ is the ultraviolet-finite mutual information of the two regions, including the electric sectors.

\subsection{Area and matter entropy from one functional}
\label{subsec:master}

Put $W = \log Z_{\mathcal{T}}(S^2_L\times F)$ for one cover copy, where metric derivatives vary $L$ and $\beta$ at fixed couplings, renormalization scale, and flux-sector specification. Consider first the 3D geometry ($F = S^1_\beta$, $V_3 = 4\pi L^2\beta$). Continuing the Euclidean one-copy stress tensor to Lorentzian signature yields the block coefficients
\begin{equation}
  t_d = \frac{L\partial_L W}{2 V_3}, \qquad
  t_y = \frac{\beta\partial_\beta W}{V_3}.
  \label{eq:3d-stress}
\end{equation}
On the quotient, the Einstein tensor vanishes on $dS_2$ and equals $-L^{-2}g_{yy}$ on $S^1_\beta$, while the matter stress is twice Eq.~\eqref{eq:3d-stress}. The exact renormalized semiclassical Einstein equations are therefore
\begin{equation}
  \Lambda = 16\pi G_3 t_d, \qquad
  L^{-2} = 16\pi G_3 (t_d - t_y),
  \label{eq:3d-einstein}
\end{equation}
which determine the horizon area entropy of one cut circle as
\begin{equation}
  B = \frac{\beta}{4G_3}
  = \left(\frac{1}{2}L\partial_L - \beta\partial_\beta\right) W.
  \label{eq:3d-B}
\end{equation}
We choose $L$, $\beta$, and the matter parameters, verify $B>0$, and set $(G_3,\Lambda)$ once by Eq.~\eqref{eq:3d-einstein}; this yields an exact invariant mean solution for all times.

Next compute $s$ by the smooth single-interval replica $X_n$ in which the polar angle on $S^2_L$ has period $2\pi n$, rounding the two branch poles times $F$ before differentiating $\log[Z(X_n)/Z(X)^n]$ at $n=1$. Outside the small rounded disks, varying $n$ varies only the azimuthal metric on $S^2_L$, whose integrated one-point function is $V_3 t_d = \frac{1}{2}L\partial_L W$; integrating by parts on the closed rounded manifold automatically includes local curvature-coupling variations. Boost invariance and smooth continuity to $\eta\downarrow 0$ (where the two branch fibers remain separated) then give
\begin{equation}
  s = \left(1 - \frac{1}{2}L\partial_L\right) W.
  \label{eq:single-arc-s}
\end{equation}
Adding Eqs.~\eqref{eq:3d-B} and~\eqref{eq:single-arc-s} cancels $L\partial_L W$ identically:
\begin{equation}
  \begin{aligned}
 S_E&=B+s=(1-\beta\partial_\beta) W=\mathcal E,\\
 S_L&=2\mathcal E-I,\qquad \Delta S_{\rm gen}=\mathcal E-I.
 \end{aligned}
  \label{eq:3d-master}
\end{equation}
Quantizing the very same Euclidean functional $W = \log Z_{\mathcal{T}}(S^2_L\times S^1_\beta)$ with the compact circle $y$ as Euclidean time identifies $\mathcal{E} = (1-\beta\partial_\beta)W$ as the ordinary thermal entropy $S(e^{-\beta H_{S^2}}/Z)$ on the closed spatial sphere $S^2_L$ without an entangling cut. Every covariant local counterterm on $S^2_L\times S^1_\beta$ is linear in $\beta$ at fixed $L$ and drops out of $\mathcal{E}$ identically.

In four dimensions ($F = T^2_\beta$, $V_4 = 4\pi L^2\beta^2$), square symmetry of the torus gives equal stress coefficients $t_T = (\beta\partial_\beta W)/(2V_4)$ in both torus directions alongside $t_d = (L\partial_L W)/(2V_4)$. The exact renormalized equations $\Lambda = 16\pi G_4 t_d$ and $L^{-2} = 16\pi G_4(t_d - t_T)$ give
\begin{equation}
  B = \frac{\beta^2}{4G_4}
  = \left(\frac{1}{2}L\partial_L - \frac{1}{2}\beta\partial_\beta\right) W.
  \label{eq:4d-B}
\end{equation}
Equation~\eqref{eq:single-arc-s} is unchanged, yielding the four-dimensional master budget
\begin{equation}
  \begin{aligned}
 S_E&=\left(1-\tfrac12\beta\partial_\beta\right)W,\\
 S_L&=2S_E-I,\qquad \Delta S_{\rm gen}=S_E-I.
 \end{aligned}
  \label{eq:4d-master}
\end{equation}
Here every covariant local counterterm on the flat-fiber product $S^2_L\times T^2_\beta$ scales as $\beta^2 f(L)$ and is annihilated by $1 - \frac{1}{2}\beta\partial_\beta$, and both cut tori have vanishing Euler characteristic ($\chi(T^2)=0$). There are two sign thresholds in Eqs.~\eqref{eq:3d-master} and~\eqref{eq:4d-master}: generalized entropy decreases whenever $I > S_E$, whereas the late total remains strictly positive whenever $I < 2S_E$.

\subsection{Four-dimensional free compact photons}
\label{subsec:4d-maxwell}

Take $\mathcal{T}$ in 4D to be a single free compact $U(1)$ Maxwell field with dimensionless coupling $e = e_*/Q$ ($e_*$ fixed, $Q\in\mathbb{Z}_{>0}$), so the quotient carries one orientable doublet of compact photons exchanged across $J_4$. Define the aspect ratio $t = L/\beta \gg 1$, and prepare the zero spatial $T^2$-flux sector; metric derivatives in Eq.~\eqref{eq:4d-master} are taken at fixed $Q$ in this zero spatial torus-flux sector rather than in an unrestricted thermal trace (the omitted torus-winding images cost $8\pi^3 t^2/e^2$ per squared winding and are exponentially negligible at large $Q/t$).

Evaluate $W$ on $S^2_L\times T^2_\beta$ in canonical units. The harmonic zero-mode integration volume scales as $e^{-b_1}$ and division by the constant gauge group supplies $e^{b_0}$; since $b_0=1$ and $b_1=2$ on $S^2\times T^2$, the global zero mode contributes $e^{-1} \propto Q$, adding $+\log Q$ to $W$. Quantized $S^2$ magnetic fluxes carry action $\pi/(2e^2 t^2)$ per squared unit, so nonzero flux sectors and their first logarithmic metric derivatives are exponentially small when $Q/t\gg 1$. After local volume and Einstein matching, Poisson summation over the two periodic $T^2_\beta$ momenta yields the large-$t$ nonlocal determinant of the two photon polarizations:
\begin{equation}
  \begin{aligned}
 W_{\rm det}&=\frac{V_4}{(4\pi)^2}\sum_{\mathbf n\ne0}\int_0^\infty\frac{d\tau}{\tau^3}\,e^{-\beta^2|\mathbf n|^2/(4\tau)}\\
 &\quad+O(1+\log t)=ct^2+O(1+\log t),\\
 c&=\frac4\pi\sum_{\mathbf n\in\mathbb Z^2\setminus\{0\}}|\mathbf n|^{-4}>0.
 \end{aligned}
  \label{eq:4d-Wdet}
\end{equation}
For $\tau \le L^2$, the subleading sphere curvature coefficient adds $O(\tau/L^2)$ inside the integral, summing over images up to $|\mathbf{n}|\lesssim t$ to $O(1+\log t)$, while the $\tau > L^2$ tail is bounded in the original compact spectrum with harmonic modes removed; the same bounds hold for first logarithmic derivatives. Taking metric derivatives at fixed $Q$ and $e_*$ before relating $Q$ to $t$, then holding $\beta$ fixed for the large-$t$ expansion, gives
\begin{align}
  W &= c\,t^2 + \log Q + O(1+\log t), \nonumber \\
  B &= 2c\,t^2 + O(1+\log t), \nonumber \\
  S_E &= 2c\,t^2 + \log Q + O(1+\log t).
  \label{eq:4d-SE}
\end{align}
The Einstein coupling is positive with $\sqrt{G_4}/\beta = O(t^{-1})$, and the dimensionless stress response at the compact scale is parametrically weak, $G_4/\beta^2 = O(t^{-2})$.

To compute the separated mutual information $I = I(A_+:A_-)$, reduce the free Maxwell field on $T^2_\beta$:
\begin{enumerate}
  \item The two torus holonomies $\oint A_y\,dy$ and $\oint A_z\,dz$ yield two independent massless compact scalars on $dS_2$ with canonical radii proportional to $1/e \propto Q$. As proved directly in Sec.~\ref{subsec:3d-maxwell} below and confirmed by the two-interval compact-boson formula~\cite{Cordova2026}, each compact scalar contributes $\log Q + O(1)$ to $I$, with $t$-independent constants because the 2D massless action is scale-free at fixed angular domains.
  \item The zero-momentum 2D compact Maxwell field carries a single conserved integer electric flux $n\in\mathbb{Z}$ with Gaussian weight $\exp(-2\pi e^2 t^2 n^2)$, read identically on both $A_+$ and $A_-$. Its Shannon entropy is $\log Q - \log t + O(1)$.
  \item All nonzero $T^2_\beta$ Kaluza--Klein momenta give massive 2D fields with $mL \ge 2\pi t$. Massive 2D vector duality reduces them to massive scalars up to local interface contact terms that cancel from $I$, and their separated cross-covariances are exponentially suppressed in $t$.
\end{enumerate}
Combining these independent sectors gives the exact leading mutual information
\begin{equation}
  I = 3\log Q + O(1+\log t).
  \label{eq:4d-I}
\end{equation}
The lower bound already follows from three commuting interior measurements---the two smeared torus holonomies and the shared electric flux integer---without invoking any continuation in replica number.

Introduce the dimensionless ratio $\lambda = \log Q/(c t^2)$. Equations~\eqref{eq:4d-master}, \eqref{eq:4d-SE}, and~\eqref{eq:4d-I} give, at every sufficiently large finite $t$,
\begin{align}
  \frac{S_E}{c t^2} &= 2 + \lambda + O\!\left(\frac{\log t}{t^2}\right), \nonumber \\
  \frac{S_L}{c t^2} &= 4 - \lambda + O\!\left(\frac{\log t}{t^2}\right), \nonumber \\
  \frac{\Delta S_{\rm gen}}{c t^2} &= 2 - 2\lambda + O\!\left(\frac{\log t}{t^2}\right).
  \label{eq:4d-budget}
\end{align}
As plotted in Fig.~\ref{fig:budget}, $S_E/(ct^2)$ rises with slope $+1$ while $S_L/(ct^2)$ falls with slope $-1$. At leading order the step changes sign at $\lambda=1$ and $S_L$ vanishes at $\lambda=4$. For $\lambda$ in any compact subinterval of $(1,4)$ both totals are positive and the step negative at sufficiently large $t$. Choosing the benchmark $\lambda = 3/2$ (setting $Q$ to the nearest integer to $\exp(\frac{3}{2}ct^2)$ before fixing $G_4,\Lambda$ from the exact metric variations) yields
\begin{equation}
  (S_E,S_L,\Delta S_{\rm gen})=\left(\tfrac72,\tfrac52,-1\right)ct^2+O(\log t).
  \label{eq:4d-example}
\end{equation}

\begin{figure}[t]
  \centering
  \includegraphics[width=\columnwidth]{budget.pdf}
  \caption{Leading four-dimensional compact-photon entropies $S_E$ (slope $+1$) and $S_L$ (slope $-1$) in units of $c t^2$ as functions of $\lambda = \log Q/(c t^2)$ on $(0,4.5]$, from Eq.~\eqref{eq:4d-budget}. The shading indicates the leading window $1 < \lambda < 4$ in which both total generalized entropies are strictly positive and $\Delta S_{\rm gen} = S_L - S_E < 0$; markers highlight the benchmark choice $\lambda = 1.5$ giving the limiting values $(S_E, S_L, \Delta S_{\rm gen})/(ct^2) = (7/2, 5/2, -1)$.}
  \label{fig:budget}
\end{figure}

\subsection{Three-dimensional free Maxwell window and electric-sewing cancellation}
\label{subsec:3d-maxwell}

The three-dimensional free compact Maxwell theory with action $F_A^2/(4e^2)$ ($e = g/Q$, with $\beta$ and $g^2\beta$ held fixed) on $dS_2(L)\times S^1_\beta / J_3$ isolates the gauge contact term. Quantizing along $y$, the spectrum on the closed spatial sphere $S^2_L$ has one transverse photon oscillator at each angular momentum $l\ge 1$ (multiplicity $2l+1$, frequency $\sqrt{l(l+1)}/L$), quantized $S^2$ magnetic flux $2\pi j$ with energy $\pi j^2/(2e^2 L^2)$, and no flat coordinate:
\begin{align}
  W &= -\beta E_{\rm vac}
  - \sum_{l\ge 1}(2l+1)\log\bigl(1 - e^{-\beta\sqrt{l(l+1)}/L}\bigr) \nonumber \\
  &\quad + \log\sum_{j\in\mathbb{Z}} e^{-\pi\beta j^2/(2e^2 L^2)}.
  \label{eq:3d-maxwell-W}
\end{align}
At fixed geometry, $W$, $s$, and $\mathcal{E} = (1-\beta\partial_\beta)W$ stay strictly bounded as $Q\to\infty$ ($e\to 0$).

In the physical-time quantization, reducing along $S^1_\beta$ decomposes the same theory into four pieces:
\begin{itemize}
  \item A 2D compact Maxwell electric integer $n\in\mathbb{Z}$ with weight proportional to $\exp(-2\pi L^2 e^2 n^2/\beta)$ (by Poisson summation), contributing Shannon entropy $\log Q - \log t + O(1)$ to a single arc and to $I$.
  \item A compact holonomy scalar $\theta = \oint A_y\,dy \sim \theta + 2\pi$ with action $(2e^2\beta)^{-1}\int(\partial\theta)^2$ (canonical radius $R_\theta = 1/(e\sqrt{\beta})\propto Q$). Its compact zero mode contributes $\log Q + O(1)$ to the single-arc entropy and $\log Q + O(1)$ to $I$.
  \item Massive Kaluza--Klein modes ($m = 2\pi|k|/\beta$), independent of $e$ and exponentially suppressed in $I$.
  \item The vector-to-scalar gauge contact determinant on the $\chi = 2$ base $S^2_L$~\cite{Donnelly2015,Ball2024},
  \begin{equation}
    Z_\chi = \left(\frac{\sqrt{2\pi\beta}}{e}\,\det{}'(\Delta_{S^1_\beta})^{-1/2}\right)^{-2}.
    \label{eq:contact-det}
  \end{equation}
  Since $\det{}'\Delta_{S^1_\beta} = \beta^2$ in zeta regularization, $\log Z_\chi = 2\log(e\sqrt{\beta/2\pi})$, contributing $-2\log Q + O(1)$ to the single-arc entropy $s$.
\end{itemize}
Both positive logarithms $+\log Q$ therefore cancel identically in $s$ and $\mathcal{E}$, leaving the bounded thermal trace~\eqref{eq:3d-maxwell-W}.

Discretizing each cut circle into $K$ electric cells gives $K-1$ nonconstant normal electric flux integers with canonical spacing $\propto e$; Riemann sums over a fixed nonsingular Gaussian yield $(K-1)\log Q + O_K(1)$ per cut circle. Relative to the renormalized $-\log Q$ per end, this is a shift of $K\log Q$ per end at leading order. Let $C$ be the classical mutual information of the two interior readings. The Holevo bound gives $C\le s_{\rm split}$ for ordinary counting entropy. A positive bare area added to $s_{\rm split}$ would therefore give $S_E^{\rm bare}\ge C$. Here measuring the shared integer and the binned holonomy already gives $C=I-O(1)$ (Supplemental Material, Sec.~S4.12). The trace conversion matters at leading order.

For the compact-scalar bound $I_{\rm scalar}(Q R_*)=\log Q+O(1)$ used in both dimensions, let $R_*$ be a fixed reference radius. At fixed canonical kinetic term, a zero-winding equatorial configuration of target circumference $2\pi QR_*$ decomposes into its reduction modulo $2\pi R_*$ plus one of $Q$ lifts. On each connected interval the lift is fixed by one incoming value and the small-circle winding; tracing the two complementary intervals dephases each visible interval's net winding modulo $Q$, while the common incoming lift is uniform and independent of the relative lift. Adding this classical label cannot decrease the joint entropy, giving $I_{\rm scalar}(QR_*) \le \log Q + I_{\rm scalar}(R_*)$ (matching the large-radius expansion of~\cite{Cordova2026}). Conversely, smoothly averaged phases on equatorial sub-arcs of $A_\pm$ have a uniform common shift and a $Q$-independent Gaussian difference variance (since the spatial zero mode cancels), giving the lower bound $\log Q - O(1)$.

At large $t = L/\beta$ with no spectators, the spherical density integral in Eq.~\eqref{eq:3d-maxwell-W} gives $W_{\rm th} \simeq 2\zeta(3)t^2$, so $\mathcal{E} \simeq 6\zeta(3)t^2$ and $B \simeq 6\zeta(3)t^2$, while $I = 2\log Q - \log t + O(1)$. Choosing $Q$ as the nearest integer to $\exp[4\zeta(3)t^2]$ yields the leading 3D positive window
\begin{equation}
  (S_E,\, S_L,\, \Delta S_{\rm gen}) = (6,\, 4,\, -2)\,\zeta(3)t^2 + o(t^2).
  \label{eq:3d-example}
\end{equation}

\emph{Response of the compact dimensions.}---The leading reduced equations admit long-wavelength growth of the circle circumference in three dimensions and of the volume-preserving torus strain in four dimensions (Supplemental Material, Sec.~S4.13). The circle mode grows as $\sinh(T/L)$ in global proper time $T$. Local weak response at the compact scale does not bound the whole future of a perturbed geometry. Equations~\eqref{eq:4d-example} and~\eqref{eq:3d-example} apply to the invariant mean solutions.

\section{Faithful charges and an interacting example}
\label{sec:comparisons}

Two natural questions arise from Secs.~\ref{sec:cap}--\ref{sec:propagating}: can the electric-sewing mechanism operate in a pure state where dynamical propagating matter carries \emph{faithful} gauge charges (terminating every Wilson line) with only a single occupied flat bundle, and does a finite positive window survive full nonlinear gauge-scalar interactions? We summarize both answers briefly (Supplemental Material, Secs.~S3 and~S4).

\subsection{Faithful charged scalars in a single flat bundle}
\label{subsec:faithful}

Consider 7D Einstein gravity on the free quotient of $dS_2(L)\times S^2(L)\times S^3(\rho L)$ by $J:(x,u,v)\mapsto (-x,-u,v)$ (odd dimension and $\chi(S^2\times S^3)=0$ eliminate any bulk Euler ambiguity). Take an ordinary one-form finite gauge group $H = \mathbb{Z}/q \times \mathbb{Z}/2 \simeq \mathbb{Z}/(2q)$ with $q$ odd and $Q = 2q$, coupled to two minimally coupled complex scalars of mass $1/L$ carrying characters
\begin{equation}
  (j,e) \longmapsto e^{2\pi i j/q}, \qquad
  (j,e) \longmapsto e^{2\pi i j/q}(-1)^e.
  \label{eq:faithful-chars}
\end{equation}
Because $q$ is odd, the second character is faithful and its powers exhaust $\widehat{H}$: charged matter terminates electric Wilson lines of every charge, with no hidden central subgroup or two-form lift. Fix a \emph{single} spatial flat bundle---trivial in $\mathbb{Z}/q$ and the geometric double-cover class $\zeta$ in $\mathbb{Z}/2$ (only four spatial flat classes exist for any odd $q$, and only one is used). Prepare the parity-pair vacuum of one complex Euclidean cover scalar~\cite{Fu2018}; the state is pure, invariant under constant frame transformations, and has no logical register to lose.

Put $\kappa = G_7/L^5$. On the Euclidean cover $S^2(L)\times S^2(L)\times S^3(\rho L)$, rotational and sphere-exchange symmetries give two smooth, $q$-independent renormalized stress coefficients $c_2(\rho)/L^7$ (on the $S^2$ blocks) and $c_3(\rho)/L^7$ (on $S^3$) for one complex cover scalar, controlled by the mass gap $L^{-2}$. In the parity-pair sum, the image term cancels pointwise, giving twice the cover stress. The exact semiclassical Einstein equations reduce to
\begin{equation}
  1 - \frac{2}{\rho^2} = 16\pi\kappa(c_2 - c_3), \qquad
  \Lambda_7 L^2 = 1 + \frac{3}{\rho^2} + 16\pi\kappa c_2.
  \label{eq:7d-einstein}
\end{equation}
Since $\partial_\rho(1-2/\rho^2)|_{\rho=\sqrt{2}} = \sqrt{2}\ne 0$, the implicit function theorem guarantees an exact root $\rho(\kappa) = \sqrt{2} + O(\kappa)$ with $\Lambda_7 > 0$ for all sufficiently small finite $\kappa>0$, with four real propagating scalar components regardless of $q$.

Take the observer at $a=\pi/4$ and cuts at $\eta_E = \pi/8$ (one $S^2\times S^3$ cut) and $\eta_L = \pi/4 + \varepsilon$ ($0<\varepsilon<\pi/32$, two cuts), each with area entropy $B = 2\pi^3\rho^3/\kappa$. Across $V$ boundary vertices and $h$ disjoint complementary caps, coherently superposing the finite gauge orbit produces $Q^{V-h}$ orthogonal equally weighted Schmidt blocks, with relative constant-frame twirling acting on the $h$ complementary caps. Including the smooth measure $Q^{-N_0(X)}$ cancels $V\log Q$ and leaves $-h\log Q$ plus the twirling entropy gain $\delta$. Writing $D = B - \log Q$, $s_*$ for the finite single-arc cover entropy of one complex scalar, and $I_L$ for the mutual information of its two lifted late visible arcs, we obtain
\begin{equation}
  S_E = D + s_*, \qquad S_L = 2(D + s_*) - I_L + \delta.
  \label{eq:7d-entropies}
\end{equation}

The two mutual informations in the ungauged scalar calculation behave differently as $\varepsilon\downarrow 0$:
\begin{enumerate}
  \item For the two complementary caps $C_1,C_2$ at $\eta_L$, each marginal of the ungauged two-field state $\sigma$ is invariant under its own constant frame, so relative twirling leaves both marginals fixed and obeys
  \begin{equation}
    0 \le \delta = I(C_1:C_2)_\sigma - I(C_1:C_2)_{\bar\sigma}
    \le I(C_1:C_2)_\sigma \le K_0,
    \label{eq:twirl-bound}
  \end{equation}
  where $K_0$ is independent of $q$ and $\varepsilon$: projecting the causal shadows of $C_1,C_2$ onto $\eta=\pi/4$ places them inside two fixed separated arcs, where massive Gaussian cross-kernels are smooth and give a finite bound uniform near $\rho=\sqrt{2}$.
  \item Conversely, the visible-side mutual information $I_L$ diverges as $\varepsilon\downarrow 0$. Smearing the constant harmonic on $S^2\times S^3$ of one real component with unit-integral bumps supported in $(2\varepsilon,3\varepsilon)$ and $(-3\varepsilon,-2\varepsilon)$ samples the 2D Hadamard logarithm $-c_H\log|x-y|+O(1)$ ($c_H>0$), giving variances and covariance $c_H\log(1/\varepsilon)+O(1)$, correlation tending to $1$, and diverging Gaussian mutual information $-\frac{1}{2}\log(1-\mathrm{corr}^2)\to\infty$.
\end{enumerate}

Fix a small $\varepsilon$ such that $I_L > 16(K_0 + |s_*| + 1)$ uniformly near $\rho=\sqrt{2}$, then choose small finite $\kappa$ so that $G_7^{1/5}\ll\varepsilon L$ and $B$ exceeds these constants. Setting $q$ to the nearest odd integer to $\frac{1}{2}\exp(B + s_* - \frac{3}{4}I_L)$ yields rounding error $|e|<1$ in $D+s_*$, hence
\begin{align}
  D &> 0, \qquad S_E = \frac{3}{4}I_L + e, \qquad S_L = \frac{1}{2}I_L + 2e + \delta, \nonumber \\
  \Delta S_{\rm gen} &= -\frac{1}{4}I_L + e + \delta < -\frac{1}{8}I_L < 0.
  \label{eq:7d-result}
\end{align}
Omitting the $S^3$ factor gives an immediate four-dimensional specialization on $(dS_2(L)\times S^2(L))/J$ with exact equation $\Lambda_R = L^{-2} + 16\pi G_4 C$, $B = \pi L^2/G_4$, and identical inequalities at vanishing independent Euler coupling; $C$ denotes the common stress coefficient of one complex cover scalar (Supplemental Material, Sec.~S3).

\subsection{Finite interacting compact Higgs window}
\label{subsec:higgs}

Return to the 3D orientation quotient $(dS_2(L)\times S^1_\beta)/J_3$ of Sec.~\ref{sec:propagating} and replace the free photon with an interacting compact $U(1)$ connection $A$ of kinetic term $Q^2 F_A^2/(4g^2)$ coupled to a dynamical complex charge-$Q$ scalar $\Phi$ with Higgs potential $u(|\Phi|^2 - v^2)^2$ at fixed finite $g,u,v>0$ (keeping an electric one-form symmetry), plus $n_0$ independent neutral scalars of mass $1/\beta$. Rescaling $b = QA$ makes the local action that of a single fixed unit-charge Higgs model, while globally the thermal trace on $S^2_L$ restricts to magnetic-flux sectors divisible by $Q$ (the $Q$ holonomy roots around $S^1_\beta$ cancel the order-$Q$ constant gauge kernel):
\begin{equation}
  Z_Q = \sum_{j\in\mathbb{Z}} Z^{(1)}_{Qj}, \qquad
  Z^{(1)}_0 \le Z_Q \le Z_1.
  \label{eq:higgs-Z}
\end{equation}
Consequently, at fixed geometry the single-copy thermal entropy $\mathcal{E}_Q$ and area-pressure contribution $|B_Q|$ remain uniformly bounded as $Q$ grows, retaining all propagating modes, radial fluctuations, and finite-action vortices inside the interacting trace.

Use the continuum Higgs theory with finite separated mutual information $I_Q$ on $A_\pm$ at each fixed $Q$. Smoothly averaged holonomy readings around $S^1_\beta$ shift together by $2\pi/Q$ under flat root translations. Conditional on zero net magnetic flux in the Euclidean integral, the phase difference is a smeared $b$ flux divided by $Q$. Its distribution in bin units is fixed; other sectors have vanishing total weight as $Q$ increases. The normal electric flux modulo $Q$ gives a second shared reading. Together the two measurements yield $I_Q\ge (2-o(1))\log Q$ at fixed geometry (Supplemental Material, Secs.~S4.6 and S4.9). The finite choice below uses $I_Q$ itself.

Fix large $t=L/\beta$ so that one neutral scalar of mass $1/\beta$ has area contribution $b_0>0$, thermal entropy $s_0>0$ (both $\propto t^2$), and exponentially small separated mutual information $i_0 < s_0/16$. Choose one finite $Q$ large enough that $\mathcal{E}_Q + s_0 < I_Q/32$ and $(3I_Q/(4s_0)-1/2)b_0 > |B_Q|$, set $n_0$ to the nearest integer to $3I_Q/(4s_0)$, and determine $(G_3,\Lambda)$ once from Eq.~\eqref{eq:3d-einstein}. Since $I_Q \le I_{\rm tot} = I_Q + n_0 i_0 < \frac{17}{16}I_Q$, Eq.~\eqref{eq:3d-master} yields directly in units of $I_Q$:
\begin{equation}
  \frac{23}{32}I_Q < S_E < \frac{25}{32}I_Q, \quad
  S_L > \frac{3}{8}I_Q, \quad
  \Delta S_{\rm gen} < -\frac{7}{32}I_Q.
  \label{eq:higgs-window}
\end{equation}
This establishes a strictly positive finite window for an interacting gauge-scalar theory on the exact invariant mean solution, subject to the same compactification-moduli scope noted in Sec.~\ref{subsec:3d-maxwell} (Supplemental Material, Sec.~S4).

\section{Smooth cuts on fixed generators}
\label{sec:controls}

To isolate the distinct roles of horizon growth and accessible information when no new generators enter and cut topology stays fixed, we close with two brief smooth controls: an equal-area entropy reduction using ordinary free Maxwell currents, and the reverse---a shrinking cosmological sphere ahead of a classical braiding pulse (Supplemental Material, Secs.~S5 and~S6).

\subsection{Equal-area Maxwell-current retuning on a small torus}
\label{subsec:s5}

We use the conformal torus, four-current matching and residual stress square of Ref.~\cite{WenNull2026}. That construction added a rank-one covariance to match the stress. Here we retune one of two translated pulses at fixed metric and use a pure coherent displacement to supply the residual.

Consider 4D gravity with $\Lambda=0$ and $G_4 = \bar{G}/N$ on the null Weyl geometry $\mathbb{R}^{1,1}\times T^2$ with square coordinate torus area $A$:
\begin{equation}
  ds^2 = f(u)^{-2}(-2\,du\,dv + dx^2 + dy^2), \qquad
  A = 3\bar{G}.
  \label{eq:null-weyl}
\end{equation}
Take $N$ copies of two free zero-flux reduced Maxwell fields and one periodic massless Dirac field. Flat vacuum stresses cancel mode by mode, and the conformal vacuum anomaly stress vanishes because the scalar and Weyl curvatures and the square of the Ricci endomorphism vanish. Keep the opposite-chirality modes, nonzero transverse modes, and spinors in their conformally transported flat vacua; the two transverse zero-momentum polarizations of each Maxwell field supply $c_{\rm ch}=4$ chiral $u$-currents $F_{ui}=J_i(u)/\sqrt{A}$. The Einstein tensor has only $G_{uu}=2f''/f$, requiring flat null stress per copy $t_{\rm req} = f''/(4\pi\bar{G}f^3)$ (primes denote $u$-derivatives). The future-complete observer $v=-d_0^2/u$ ($u>0$, fixed $x,y$) has horizon $v=0$, and complete cuts $u+v=a$ have exterior $u>a, v<0$ with fixed generator labels.

Reparametrizing the four current covariances by an increasing diffeomorphism $Y(u)$ with $y = \log Y' = y_0 + z$, where $\alpha = 3A/(c_{\rm ch}\bar{G}) = 9/4$ and $y_0 = \alpha(f^{-2}-1)$, yields current stress $t_Y = \frac{c_{\rm ch}}{12\pi A}(-y''/2 + (y')^2/4)$ and residual stress slack
\begin{align}
  D &= \frac{12\pi A}{c_{\rm ch}}(t_{\rm req} - t_Y)
  = D_0 + \frac{1}{2}(z'' - y_0' z') - \frac{1}{4}(z')^2, \nonumber \\
  D_0 &= \frac{\alpha(3f^2 - \alpha)(f')^2}{f^6}.
  \label{eq:null-slack}
\end{align}
Choose two translated pulses $Y_0(u) = u + \varepsilon[B(u)+B(u-D_*)]$ with small $\varepsilon$ and $f^{-2} = 1 + \alpha^{-1}\log Y_0'$ (so $3f^2 > \alpha$ and $D_0 > 0$ wherever $f'\ne 0$). Select translated cuts $a_1$ and $a_2 = a_1 + D_*$ where $f'\ne 0$, and deform only inside a compact subinterval around $a_2$ by $Y = Y_0 + \tau B_2$ with $B_2'(a_2)>0$ and $0<\tau\ll 1$, keeping $D>0$ there and $D\ge0$ everywhere. Supply the remaining positive stress $P^2 = c_{\rm ch}D/(12\pi A)$ by a coherent Maxwell wave $du\wedge(P_x dx + P_y dy)$ of vanishing zero-frequency integral (setting $P_x+iP_y = P(u)\exp[\frac{2\pi i}{I_P}\int_{-\infty}^u P(\tilde{u})\,d\tilde{u}]$ when $I_P = \int P\,du \ne 0$). This coherent displacement solves the exact mean Einstein equation at the same $f(u)$ while preserving the covariance and contributing zero subsystem entropy change.

Because the vacuum modular group on $(a,\infty)$ is geometric dilation, there is a vacuum-preserving conditional expectation onto the stress-tensor subnet. Both the vacuum and the diffeomorphism state factor through it, giving equal relative entropies for the subnet and the full current algebra. By Panebianco~\cite{Panebianco2019} (Theorem~6), the reparametrized currents contribute $\Delta S_{\rm out}(a) = -(c_{\rm ch}/12)y(a)$. Since the reference flat regions and local Weyl germs coincide at $a_1$ and $a_2$, both gravitational and reference entropies cancel ($\Delta A = 0$), yielding
\begin{equation}
  \Delta S_{\rm gen}^{\rm mean}
  = -\frac{N c_{\rm ch}}{12}\log\!\left(1 + \frac{\tau B_2'(a_2)}{Y_0'(a_2)}\right) < 0,
  \qquad \Delta A = 0.
  \label{eq:s5-result}
\end{equation}

The whole-pulse energy obstruction in Ref.~\cite{WenNull2026} uses both tails. For the present current family there is a one-sided entropy bound. Along the family~\eqref{eq:null-weyl}, the area derivative cancels $(c_{\rm ch}/12)y_0'$, leaving $S_{\rm gen}'/N = -(c_{\rm ch}/12)z'$. Whenever $A/f^2 \ge c_{\rm ch}\bar{G}$ everywhere to the future of a cut, $D_0 \le 0$ and $D \ge 0$ enforce
\begin{equation}
  (e^{-y_0} z')' \ge e^{-y_0}\bigl[(z')^2/2 - 2D_0\bigr] \ge 0.
  \label{eq:s5-obstruction}
\end{equation}
Because $z'=0$ on the future tail, $z' \le 0$ at the cut, forbidding any decrease. In our example $A=3\bar G$ and the full periodic zero sector, including the Dirac field, has six chiral units. This gives the order-one response parameter $6\bar G/A$ in the low-frequency constraint (Supplemental Material, Sec.~S5.5). The entropy sign here is a result for the mean equations.

\subsection{A shrinking sphere before a scalar pulse}
\label{subsec:s6}

Can a later change of the expansion rate make the area entropy fall faster than the matter entropy grows, even on two earlier cuts in a canonical epoch? We use an expanding cosmology (Supplemental Material, Sec.~S6), distinct from the bounce of Ref.~\cite{WenBounce2026}. In a spatially flat four-dimensional Friedmann--Lemaître--Robertson--Walker (FLRW) spacetime with $n=\log a$, $L(n)=1/H(n)$, and $8\pi G_4 = 1/(NM^2)$ ($h/M \ll 1$, where $h = H(0)$), couple Einstein gravity to a classical nonlinear cubic scalar $\mathcal{L} = K(\phi,X) - G_3(\phi,X)\Box\phi$, $X=-(\nabla\phi)^2/2$, with a braiding function $G_3$~\cite{Deffayet2010,Kobayashi2011} and $N$ free massless quantum Dirac fields in the conformal Minkowski vacuum.

The central future-complete observer's event horizon has proper radius
\begin{equation}
  R(n) = \int_0^\infty e^{-v} L(n+v)\,dv.
  \label{eq:flrw-R}
\end{equation}
Compare only the two early cuts at $n_1 = 0$ and $n_2 = 3/2$. Noncanonical terms turn on only at $n=7/4$, scalar--metric kinetic braiding at $n=2$, and both switch off by $n=25/4$, after which the scalar settles into a positive canonical potential minimum with late mass squared $0.29 H_\infty^2$. Both cut neighborhoods therefore have purely Einstein gravity and an ordinary minimally coupled scalar off shell, and the quantum Dirac stress (including its Euler trace anomaly) is incorporated into the exact background reconstruction.

On the later plateau the null energy condition (NEC) fails, with $\epsilon=-\dot H/H^2<0$. The action reconstructed in Supplemental Material, Secs.~S6.2--S6.5, keeps the scalar kinetic and gradient coefficients positive on this trajectory. The scalar sound speed squared is $1/2$ on the pulse and returns smoothly to unity; tensors and fermions propagate at unity. Writing $r_i = h R(n_i)$, the rising future Hubble plateau and Eq.~\eqref{eq:flrw-R} force the event horizon to shrink between the two early cuts---even though the apparent horizon $L(n)$ increases there:
\begin{equation}
  r_2 < 0.967, \quad
  r_1 \ge 1 - e^{-3/2} + e^{-3/2} r_2, \quad
  r_1^2 - r_2^2 > 0.040.
  \label{eq:s6-radii}
\end{equation}
Beyond $n=10$, the homogeneous trajectory cannot reenter the mixing region, and any continuation with $hL\le 2$ shifts either $r_i$ by less than $0.00041$.

In the matched conformal-anomaly scheme, the sole nonconstant finite entropy term of each massless Dirac field on the ball of proper radius $R$ is $-4 a_D \log(\mu R)$ with $a_D = 11/360$~\cite{Casini2011}; conical Euler terms coincide at the two cuts and Weyl and traceless-extrinsic terms vanish. The saddle difference is therefore
\begin{align}
  \frac{S_{\rm gen}[C_2] - S_{\rm gen}[C_1]}{N}
  &= 8\pi^2\frac{M^2}{h^2}(r_2^2 - r_1^2)
  + \frac{11}{90}\log\!\left(\frac{r_1}{r_2}\right) \nonumber \\
  &< -3\frac{M^2}{h^2},
  \label{eq:s6-result}
\end{align}
where the Dirac entropy increases by less than $0.05$ per field while the area drop exceeds $3.15 M^2/h^2$ per copy.

Equation~\eqref{eq:s6-result} directly bypasses the classical null-focusing premise of Wall's proof~\cite{Wall2012} by placing a finite-amplitude classical NEC violation in the future of both cuts. To test the same matter law off the isotropic trajectory, consider homogeneous $\mathbb{R}\times S^2$ (Kantowski--Sachs) initial data on the $c_s^2=1/2$ braiding plateau with spatial curvature matching the shear squared, ${}^{(3)}R = \sum_i \sigma_i^2$. This preserves the gravitational constraints at tree level while shifting the directional scalar propagation speeds squared to
\begin{equation}
  c_i^2 = c_s^2 + \frac{1}{2}\sum_j q_j^2 - q_i, \qquad
  q_i = \frac{2 g\dot\phi\sigma_i}{D},
  \label{eq:s6-shear}
\end{equation}
where $D$ is the scalar kinetic coefficient, $g=\partial_X G_3$ on the trajectory, and $\sigma_i$ are the trace-free shifts of the directional expansion rates. At the trace-free shear choice $q = (-2/3,\, 1/3,\, 1/3)$, Eq.~\eqref{eq:s6-shear} yields $(c_1^2, c_2^2, c_3^2) = (3/2,\, 1/2,\, 1/2)$, exposing superluminal propagation off the isotropic trajectory. A causal microscopic realization of this nonlinear classical matter law remains open.

\section{Discussion}
\label{sec:discussion}

In the finite-coupling semiclassical theories above, a gain in horizon area need not compensate for the loss of accessible entropy. The paired-field comparison has a particularly direct test: the same geometry gives opposite signs for a definite product orbit and the normalized identity. A register-only explanation requires a disappearing Hilbert factor of dimension $D_0>e^B$ for added area entropy $B$. On the hyperbolic surface, the construction reduces the cost of losing the factor by narrowing two openings while matching the local corner data.

The compact photons instead carry information in a pure state with a fixed number of polarizations. The choice of gauge trace enters the absolute entropy of one region, while the separated correlations survive the local subtraction. The condition $S_E<I<2S_E$ distinguishes a decrease from a negative late entropy. Extending this comparison to fluctuating geometry would require the actual future endpoint set, the exterior algebra and the entropy on its cuts in the same gravitational state.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820327/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820327}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}